\documentclass[11pt]{article}
\usepackage[utf8]{inputenc}
\usepackage[T1]{fontenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[margin=1in]{geometry}
\usepackage{booktabs}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}

\title{Computation Tree Logic (CTL), Fixed-Point Equivalences, and Explicit Model Checking in Lean~4}
\author{Contributed by Jaden Wong}
\date{December 29, 2026}

\begin{document}
\sloppy
\maketitle

\begin{abstract}
We present a self-contained, zero-import Lean~4.37.1 formalization (\texttt{CTLModelChecking.lean}, namespace \texttt{CTLModelChecking}, 1{,}534 lines, 60{,}813 bytes) of Computation Tree Logic (CTL), its exact Knaster--Tarski fixed-point semantics, its duality and expressibility laws, and a verified explicit bottom-up labeling model checker for finite Kripke structures. Working solely over Lean's core library---with no Mathlib dependencies, no \texttt{sorry}s, no \texttt{native\_decide}, and no custom axioms---we machine-check: (i)~left-total finite Kripke structures on $\mathrm{Fin}\,n$, infinite-path branching-time semantics, and the full syntax of CTL ($\mathsf{EX}$, $\mathsf{AX}$, $\mathsf{EF}$, $\mathsf{AG}$, $\mathsf{AF}$, $\mathsf{EG}$, $\mathsf{EU}$, $\mathsf{AU}$ alongside Boolean connectives); (ii)~the Knaster--Tarski complete-lattice theory for state predicates $\mathrm{Fin}\,n \to \mathrm{Prop}$, including least and greatest fixed points, uniqueness, and order-dual De~Morgan identities; (iii)~exact fixed-point characterizations for all six recursive temporal operators ($\mathsf{EF}\,p = \mu X.\, p \lor \mathsf{EX}\,X$, $\mathsf{AG}\,p = \nu X.\, p \land \mathsf{AX}\,X$, $\mathsf{AF}\,p = \mu X.\, p \lor \mathsf{AX}\,X$, $\mathsf{EG}\,p = \nu X.\, p \land \mathsf{EX}\,X$, $\mathsf{E}[p\,\mathsf{U}\,q] = \mu X.\, q \lor (p \land \mathsf{EX}\,X)$, and $\mathsf{A}[p\,\mathsf{U}\,q] = \mu X.\, q \lor (p \land \mathsf{AX}\,X)$), together with one-step unfolding equations; (iv)~full duality laws ($\lnot\mathsf{AX}\,p \leftrightarrow \mathsf{EX}\,\lnot p$, $\lnot\mathsf{EX}\,p \leftrightarrow \mathsf{AX}\,\lnot p$, $\lnot\mathsf{EF}\,p \leftrightarrow \mathsf{AG}\,\lnot p$, $\lnot\mathsf{AG}\,p \leftrightarrow \mathsf{EF}\,\lnot p$, $\lnot\mathsf{AF}\,p \leftrightarrow \mathsf{EG}\,\lnot p$, $\lnot\mathsf{EG}\,p \leftrightarrow \mathsf{AF}\,\lnot p$), the exact reduction $\mathsf{A}[p\,\mathsf{U}\,q] \leftrightarrow \lnot(\mathsf{E}[\lnot q\,\mathsf{U}\,(\lnot p \land \lnot q)] \lor \mathsf{EG}\,\lnot q)$, and the weak-until negation law for $\mathsf{EU}$; (v)~a self-contained cardinality proof that ascending and descending Kleene iterations stabilize in at most $n$ steps and coincide with $\mathrm{lfp}$ and $\mathrm{gfp}$, yielding a computable bottom-up CTL labeling model checker (\texttt{mc}) with early-stopping fixed-point detection proved sound and complete against infinite-path semantics; and (vi)~three concrete transition-system witnesses illustrating periodic liveness, branching-time separation between $\mathsf{EF}$/$\mathsf{AG}\,\mathsf{EF}$ and $\mathsf{AF}$/$\mathsf{AG}\,\mathsf{AF}$, and tightness of the $n$-iteration bound. All 30 audited declarations compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, and only standard Lean axioms (14 using \texttt{[propext, Classical.choice, Quot.sound]}, 8 using \texttt{[Classical.choice]}, 2 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext, Classical.choice]}, and 5 using no axioms at all).
\end{abstract}


\section{Introduction}
Computation Tree Logic (CTL), introduced by Clarke and Emerson \cite{clarke1981} and Queille and Sifakis \cite{queille1982}, is a cornerstone branching-time temporal logic for specifying and verifying reactive finite-state systems. Its practical success rests on two classical mathematical pillars: exact least and greatest fixed-point characterizations of its path-quantified temporal operators over the complete lattice of state subsets \cite{tarski1955}, and explicit bottom-up state labeling via finite Kleene iteration that terminates in at most $|S|$ steps \cite{baier2008,clarke2018}.

This manuscript accompanies a single-file, zero-import Lean~4.37.1 formalization (\texttt{CTLModelChecking.lean}, namespace \texttt{CTLModelChecking}). Every definition, lattice theorem, fixed-point equivalence, duality identity, stabilization bound, correctness theorem, and concrete witness is verified directly by the Lean~4.37.1 kernel \cite{moura2021} using only Lean's core library---with no Mathlib, no \texttt{sorry}s, no \texttt{admit}s, no \texttt{native\_decide}, and no custom axioms. The complete verification transcript and \texttt{\#print axioms} audit of 30 key declarations are recorded verbatim in \texttt{anc/verification.log}.

\section{Finite Kripke Structures and Infinite-Path Semantics}
\label{sec:model}

We represent state predicates on a finite state space of size $n$ as $\mathrm{Pred}\,n := \mathrm{Fin}\,n \to \mathrm{Prop}$, equipped with pointwise inclusion $\mathrm{Sub}\,P\,Q := \forall s,\, P\,s \to Q\,s$, pointwise complement $\mathrm{compl}\,P := \lambda s.\, \lnot P\,s$, bottom $\bot := \lambda \_.\,\mathrm{False}$, and top $\top := \lambda \_.\,\mathrm{True}$. Function extensionality and propositional extensionality yield antisymmetry (\texttt{Sub.antisymm}) and involutivity (\texttt{compl\_compl}).

\begin{definition}[Finite Kripke Structure and Infinite Paths]
A \emph{Kripke structure} (\texttt{Kripke n AP}) over atomic proposition type $\mathrm{AP}$ consists of a transition relation $\mathrm{step} : \mathrm{Fin}\,n \to \mathrm{Fin}\,n \to \mathrm{Prop}$, a labeling relation $\mathrm{label} : \mathrm{Fin}\,n \to \mathrm{AP} \to \mathrm{Prop}$, and a left-totality witness $\forall s \in \mathrm{Fin}\,n,\; \exists t \in \mathrm{Fin}\,n,\; \mathrm{step}\,s\,t$. An \emph{infinite path starting at $s$} (\texttt{PathFrom K s}) is a sequence $\pi : \mathbb{N} \to \mathrm{Fin}\,n$ with $\pi(0) = s$ and $\mathrm{step}\,(\pi(i))\,(\pi(i+1))$ for all $i \in \mathbb{N}$.
\end{definition}

We define single-step prefixing (\texttt{PathFrom.cons}) and suffix extraction (\texttt{PathFrom.tail}), together with three classical path-existence principles:
\begin{enumerate}
\item (\texttt{PathFrom.exists\_from}) By left-totality and recursion with \texttt{Classical.choose}, every state $s$ admits at least one infinite path (\texttt{defaultFrom K s}).
\item (\texttt{PathFrom.exists\_invariant\_path}) If every state in $X$ has an $X$-successor, then every $s \in X$ initiates an infinite path staying entirely inside $X$.
\item (\texttt{PathFrom.exists\_path\_stay\_or\_stop}) If every state in $X$ either satisfies $\mathrm{stop}$ or has an $X$-successor, then every $s \in X$ initiates an infinite path that stays in $X$ until (if ever) visiting a $\mathrm{stop}$ state, and continues arbitrarily thereafter.
\end{enumerate}

The inductive syntax \texttt{CTL AP} covers Boolean connectives ($\top$, $\bot$, atomic propositions, $\lnot$, $\land$, $\lor$, $\to$) and all eight temporal modalities ($\mathsf{EX}$, $\mathsf{AX}$, $\mathsf{EF}$, $\mathsf{AG}$, $\mathsf{AF}$, $\mathsf{EG}$, $\mathsf{EU}$, $\mathsf{AU}$). Define the one-step modal predecessor transformers:
\[
\mathrm{preE}\,K\,X\,s := \exists t,\; \mathrm{step}\,s\,t \land X\,t,
\qquad
\mathrm{preA}\,K\,X\,s := \forall t,\; \mathrm{step}\,s\,t \to X\,t.
\]
Semantic satisfaction \texttt{sat K} maps each temporal operator directly to its branching-time infinite-path definition:
\begin{align*}
\mathrm{semEX}\,K\,p\,s &:= \exists \pi \in \mathrm{PathFrom}\,K\,s,\; p(\pi(1)), &
\mathrm{semAX}\,K\,p\,s &:= \forall \pi \in \mathrm{PathFrom}\,K\,s,\; p(\pi(1)), \\
\mathrm{semEF}\,K\,p\,s &:= \exists \pi,\; \exists i,\; p(\pi(i)), &
\mathrm{semAG}\,K\,p\,s &:= \forall \pi,\; \forall i,\; p(\pi(i)), \\
\mathrm{semAF}\,K\,p\,s &:= \forall \pi,\; \exists i,\; p(\pi(i)), &
\mathrm{semEG}\,K\,p\,s &:= \exists \pi,\; \forall i,\; p(\pi(i)),
\end{align*}
\vspace{-1.4em}
\begin{align*}
\mathrm{semEU}\,K\,p\,q\,s &:= \exists \pi,\; \exists i,\; q(\pi(i)) \land \forall j < i,\; p(\pi(j)), \\
\mathrm{semAU}\,K\,p\,q\,s &:= \forall \pi,\; \exists i,\; q(\pi(i)) \land \forall j < i,\; p(\pi(j)).
\end{align*}
Left-totality immediately yields the one-step equivalences $\mathrm{semEX}\,K\,p\,s \leftrightarrow \mathrm{preE}\,K\,p\,s$ (\texttt{semEX\_iff\_preE}) and $\mathrm{semAX}\,K\,p\,s \leftrightarrow \mathrm{preA}\,K\,p\,s$ (\texttt{semAX\_iff\_preA}), as well as $\mathsf{EF}\,p \leftrightarrow \mathsf{E}[\top\,\mathsf{U}\,p]$ and $\mathsf{AF}\,p \leftrightarrow \mathsf{A}[\top\,\mathsf{U}\,p]$.

\section{Knaster--Tarski Fixed Points and CTL Characterizations}
\label{sec:fixpoints}

For any transformer $F : \mathrm{Pred}\,n \to \mathrm{Pred}\,n$, we define monotonicity ($\mathrm{Sub}\,X\,Y \to \mathrm{Sub}\,(F\,X)\,(F\,Y)$), least and greatest fixed points via Knaster--Tarski intersection and union, and the order dual $\mathrm{dualOp}\,F\,X := \mathrm{compl}\,(F\,(\mathrm{compl}\,X))$:
\[
\mathrm{lfp}\,F\,s := \forall X,\; \mathrm{Sub}\,(F\,X)\,X \to X\,s,
\qquad
\mathrm{gfp}\,F\,s := \exists X,\; \mathrm{Sub}\,X\,(F\,X) \land X\,s.
\]

\begin{theorem}[Knaster--Tarski Fixed-Point Theorem]
For every monotone transformer $F : \mathrm{Pred}\,n \to \mathrm{Pred}\,n$:
\begin{enumerate}
\item (\texttt{lfp\_is\_fixpoint}, \texttt{lfp\_least}, \texttt{lfp\_unique}) $\mathrm{lfp}\,F$ is a fixed point of $F$ ($F\,(\mathrm{lfp}\,F)\,s \leftrightarrow \mathrm{lfp}\,F\,s$), is contained in every pre-fixed point ($\mathrm{Sub}\,(F\,X)\,X \to \mathrm{Sub}\,(\mathrm{lfp}\,F)\,X$), and is the unique least fixed point of $F$.
\item (\texttt{gfp\_is\_fixpoint}, \texttt{gfp\_greatest}, \texttt{gfp\_unique}) $\mathrm{gfp}\,F$ is a fixed point of $F$ ($F\,(\mathrm{gfp}\,F)\,s \leftrightarrow \mathrm{gfp}\,F\,s$), contains every post-fixed point ($\mathrm{Sub}\,X\,(F\,X) \to \mathrm{Sub}\,X\,(\mathrm{gfp}\,F)$), and is the unique greatest fixed point of $F$.
\item (\texttt{not\_lfp\_iff\_gfp\_dual}, \texttt{not\_gfp\_iff\_lfp\_dual}) Even without assuming monotonicity, $\lnot\,\mathrm{lfp}\,F\,s \leftrightarrow \mathrm{gfp}\,(\mathrm{dualOp}\,F)\,s$ and $\lnot\,\mathrm{gfp}\,F\,s \leftrightarrow \mathrm{lfp}\,(\mathrm{dualOp}\,F)\,s$.
\end{enumerate}
\end{theorem}

Note that \texttt{lfp\_is\_fixpoint}, \texttt{lfp\_least}, \texttt{gfp\_is\_fixpoint}, and \texttt{gfp\_greatest} are completely constructive and depend on no Lean axioms at all.

We define the six monotone predicate transformers:
\begin{align*}
F_{\mathsf{EF}}(p)(X) &:= \lambda s.\, p\,s \lor \mathrm{preE}\,K\,X\,s, &
F_{\mathsf{AG}}(p)(X) &:= \lambda s.\, p\,s \land \mathrm{preA}\,K\,X\,s, \\
F_{\mathsf{AF}}(p)(X) &:= \lambda s.\, p\,s \lor \mathrm{preA}\,K\,X\,s, &
F_{\mathsf{EG}}(p)(X) &:= \lambda s.\, p\,s \land \mathrm{preE}\,K\,X\,s, \\
F_{\mathsf{EU}}(p,q)(X) &:= \lambda s.\, q\,s \lor (p\,s \land \mathrm{preE}\,K\,X\,s), &
F_{\mathsf{AU}}(p,q)(X) &:= \lambda s.\, q\,s \lor (p\,s \land \mathrm{preA}\,K\,X\,s).
\end{align*}

\begin{theorem}[Exact Fixed-Point Characterizations of CTL]
For every Kripke structure $K$ on $\mathrm{Fin}\,n$, all predicates $p, q : \mathrm{Pred}\,n$, and every state $s \in \mathrm{Fin}\,n$:
\begin{align*}
\mathrm{semEF}\,K\,p\,s &\leftrightarrow \mathrm{lfp}\,(F_{\mathsf{EF}}(p))\,s & (\text{\normalfont\texttt{ef\_eq\_lfp}}), \\
\mathrm{semAG}\,K\,p\,s &\leftrightarrow \mathrm{gfp}\,(F_{\mathsf{AG}}(p))\,s & (\text{\normalfont\texttt{ag\_eq\_gfp}}), \\
\mathrm{semAF}\,K\,p\,s &\leftrightarrow \mathrm{lfp}\,(F_{\mathsf{AF}}(p))\,s & (\text{\normalfont\texttt{af\_eq\_lfp}}), \\
\mathrm{semEG}\,K\,p\,s &\leftrightarrow \mathrm{gfp}\,(F_{\mathsf{EG}}(p))\,s & (\text{\normalfont\texttt{eg\_eq\_gfp}}), \\
\mathrm{semEU}\,K\,p\,q\,s &\leftrightarrow \mathrm{lfp}\,(F_{\mathsf{EU}}(p,q))\,s & (\text{\normalfont\texttt{eu\_eq\_lfp}}), \\
\mathrm{semAU}\,K\,p\,q\,s &\leftrightarrow \mathrm{lfp}\,(F_{\mathsf{AU}}(p,q))\,s & (\text{\normalfont\texttt{au\_eq\_lfp}}).
\end{align*}
\end{theorem}
\begin{proof}[Proof outline]
For the existential reachability operators ($\mathsf{EF}$ and $\mathsf{EU}$), the forward direction inducts backwards along the finite witness prefix to the target state, while the converse exhibits the semantic predicate itself as a pre-fixed point using \texttt{PathFrom.cons} and \texttt{PathFrom.defaultFrom}. For $\mathsf{AG}$ and $\mathsf{EG}$, the forward direction exhibits the semantic predicate as a post-fixed point; the converse inducts forward along any path ($\mathsf{AG}$) or constructs an infinite witness path inside the post-fixed point via \texttt{PathFrom.exists\_invariant\_path} ($\mathsf{EG}$). For $\mathsf{AF}$, the key direction follows in a few lines by duality: $\mathrm{dualOp}\,(F_{\mathsf{AF}}(p)) = F_{\mathsf{EG}}(\mathrm{compl}\,p)$, so $\lnot\,\mathrm{lfp}\,(F_{\mathsf{AF}}(p))\,s$ yields $\mathrm{gfp}\,(F_{\mathsf{EG}}(\mathrm{compl}\,p))\,s$, hence a counterexample path via \texttt{eg\_eq\_gfp}. Finally, for $\mathsf{AU}$, if $s \notin \mathrm{lfp}\,(F_{\mathsf{AU}}(p,q))$, every state $u$ in $X := \mathrm{compl}\,(\mathrm{lfp}\,(F_{\mathsf{AU}}(p,q)))$ satisfies $\lnot q\,u$ and either $\lnot p\,u$ or has an $X$-successor; applying \texttt{PathFrom.exists\_path\_stay\_or\_stop} with $\mathrm{stop} := \mathrm{compl}\,p$ produces an infinite counterexample path refuting $\mathrm{semAU}\,K\,p\,q\,s$.
\end{proof}

Each characterization immediately implies the corresponding one-step expansion law (\texttt{ef\_unfold}, \texttt{ag\_unfold}, \texttt{af\_unfold}, \texttt{eg\_unfold}, \texttt{eu\_unfold}, \texttt{au\_unfold}) by applying \texttt{lfp\_is\_fixpoint} or \texttt{gfp\_is\_fixpoint}.

\section{Duality Laws and Expressibility Identities}
\label{sec:duality}

Using classical negation and the well-ordering principle on $\mathbb{N}$ (\texttt{exists\_least\_nat}, proved directly by strong induction without external libraries), we establish the complete suite of CTL duality laws for every state $s \in \mathrm{Fin}\,n$:
\begin{itemize}
\item One-step dualities: $\lnot\,\mathsf{AX}\,p \leftrightarrow \mathsf{EX}\,\lnot p$ (\texttt{not\_ax\_iff\_ex\_not}) and $\lnot\,\mathsf{EX}\,p \leftrightarrow \mathsf{AX}\,\lnot p$ (\texttt{not\_ex\_iff\_ax\_not}).
\item Global/eventual dualities: $\lnot\,\mathsf{EF}\,p \leftrightarrow \mathsf{AG}\,\lnot p$ (\texttt{not\_ef\_iff\_ag\_not}, axiom-free), $\lnot\,\mathsf{AG}\,p \leftrightarrow \mathsf{EF}\,\lnot p$ (\texttt{not\_ag\_iff\_ef\_not}), $\lnot\,\mathsf{AF}\,p \leftrightarrow \mathsf{EG}\,\lnot p$ (\texttt{not\_af\_iff\_eg\_not}), and $\lnot\,\mathsf{EG}\,p \leftrightarrow \mathsf{AF}\,\lnot p$ (\texttt{not\_eg\_iff\_af\_not}).
\item Until reduction (\texttt{au\_iff\_not\_eu\_or\_eg}):
\[
\mathsf{A}[p\,\mathsf{U}\,q] \;\leftrightarrow\; \lnot\bigl(\mathsf{E}[\lnot q\,\mathsf{U}\,(\lnot p \land \lnot q)] \lor \mathsf{EG}\,\lnot q\bigr),
\]
together with its negated form \texttt{not\_au\_iff\_eu\_or\_eg}.
\item Existential-until duality (\texttt{not\_eu\_iff\_aw}): introducing universal weak-until $\mathrm{semAW}\,K\,p\,q\,s := \forall \pi,\; (\forall i,\, p(\pi(i))) \lor \exists i,\; q(\pi(i)) \land \forall j < i,\, p(\pi(j))$, we prove
\[
\lnot\,\mathsf{E}[p\,\mathsf{U}\,q] \;\leftrightarrow\; \mathsf{A}[\lnot q\,\mathsf{W}\,(\lnot p \land \lnot q)].
\]
\end{itemize}

\section{Kleene Stabilization and Explicit Bottom-Up Model Checker}
\label{sec:mc}

To obtain a fully computable model checker over $\mathrm{Fin}\,n$, we define executable Boolean predicates $\mathrm{BoolPred}\,n := \mathrm{Fin}\,n \to \mathrm{Bool}$, their embedding $\mathrm{toPred}\,P\,s := (P\,s = \mathrm{true})$, and computable list enumeration \texttt{allFin n : List (Fin n)} with proved length $n$ and completeness (\texttt{mem\_allFin}). The cardinality $\mathrm{cardTrue}\,P := (\mathrm{allFin}\,n).\mathrm{countP}\,P$ satisfies $0 \le \mathrm{cardTrue}\,P \le n$ (\texttt{cardTrue\_le\_n}), monotonicity (\texttt{cardTrue\_mono}), and strict monotonicity on proper inclusions (\texttt{cardTrue\_strict\_mono}).

Define $k$-fold iteration $\mathrm{iter}\,F\,0\,X := X$ and $\mathrm{iter}\,F\,(k+1)\,X := F\,(\mathrm{iter}\,F\,k\,X)$.

\begin{theorem}[Finite Stabilization in at Most $n$ Iterations]
Let $F : \mathrm{BoolPred}\,n \to \mathrm{BoolPred}\,n$ be monotone (\texttt{BMonotone F}).
\begin{enumerate}
\item (\texttt{lfp\_stabilizes\_at\_n}) There exists $k \le n$ such that $\mathrm{iter}\,F\,k\,\bot = \mathrm{iter}\,F\,(k+1)\,\bot$, and hence $\mathrm{iter}\,F\,n\,\bot$ is an exact fixed point of $F$.
\item (\texttt{gfp\_stabilizes\_at\_n}) Dually, there exists $k \le n$ such that $\mathrm{iter}\,F\,k\,\top = \mathrm{iter}\,F\,(k+1)\,\top$, and hence $\mathrm{iter}\,F\,n\,\top$ is an exact fixed point of $F$.
\item (\texttt{lfp\_iter\_eq\_lfp}, \texttt{gfp\_iter\_eq\_gfp}) Whenever $F$ agrees with a monotone propositional transformer $G$ via $\mathrm{toPred}$, we have $\mathrm{iter}\,F\,n\,\bot\,s = \mathrm{true} \leftrightarrow \mathrm{lfp}\,G\,s$ and $\mathrm{iter}\,F\,n\,\top\,s = \mathrm{true} \leftrightarrow \mathrm{gfp}\,G\,s$ for all $s \in \mathrm{Fin}\,n$.
\end{enumerate}
\end{theorem}
\begin{proof}[Proof outline]
For the ascending chain $X_k := \mathrm{iter}\,F\,k\,\bot$, if no $k \le n$ satisfied $X_k = X_{k+1}$ pointwise, strict monotonicity of \texttt{cardTrue} would give $k \le \mathrm{cardTrue}\,X_k$ for all $k \le n + 1$, contradicting $\mathrm{cardTrue}\,X_{n+1} \le n$. Once $X_k = X_{k+1}$ for some $k \le n$, \texttt{iter\_eq\_of\_step\_eq} forces $X_m = X_k$ for all $m \ge k$, so $X_n = X_{n+1} = F\,X_n$. The descending chain $Y_k := \mathrm{iter}\,F\,k\,\top$ satisfies $\mathrm{cardTrue}\,Y_k + k \le n$ by the symmetric argument. Finally, induction on $k$ places $X_k$ below every pre-fixed point of $G$ (and $Y_k$ above every post-fixed point), while the fixed-point property at $n$ supplies the reverse inclusion.
\end{proof}

A computable Kripke structure (\texttt{FinKripke n AP}) stores Boolean transition and labeling maps with a left-totality witness and embeds into \texttt{Kripke n AP} via \texttt{FinKripke.toKripke}. Using decidable pointwise equality \texttt{beqPred}, we implement early-stopping iteration \texttt{iterUntilFix F fuel X} (proved equal to \texttt{iter F fuel X} in \texttt{iterUntilFix\_eq\_iter}) and the six monotone Boolean transformers \texttt{bF\_EF}, \texttt{bF\_AG}, \texttt{bF\_AF}, \texttt{bF\_EG}, \texttt{bF\_EU}, \texttt{bF\_AU} built over computable predecessors \texttt{bpreE} and \texttt{bpreA}. The explicit bottom-up labeling model checker \texttt{mc K} evaluates each subformula bottom-up, invoking \texttt{iterUntilFix} with fuel $n$ from $\bot$ (for $\mathsf{EF}$, $\mathsf{AF}$, $\mathsf{EU}$, $\mathsf{AU}$) or $\top$ (for $\mathsf{AG}$, $\mathsf{EG}$).

\begin{theorem}[Soundness and Completeness of \texttt{mc}]
(\texttt{mc\_correct}, \texttt{mc\_sound}, \texttt{mc\_complete}) For every finite Kripke structure $K : \mathrm{FinKripke}\,n\,\mathrm{AP}$, every formula $\varphi : \mathrm{CTL}\,\mathrm{AP}$, and every state $s \in \mathrm{Fin}\,n$,
\[
\mathrm{mc}\,K\,\varphi\,s = \mathrm{true} \;\Longleftrightarrow\; \mathrm{sat}\,K.\mathrm{toKripke}\,\varphi\,s.
\]
\end{theorem}

\section{Concrete Transition-System Witnesses}
\label{sec:witnesses}

We validate the end-to-end pipeline---transferring executable \texttt{decide}-checked results (with no \texttt{native\_decide}) directly into infinite-path semantics via \texttt{mc\_sound} and \texttt{mc\_complete}---on three finite transition systems:
\begin{enumerate}
\item \textbf{2-state toggle (\texttt{toggleKripke}, \texttt{toggle\_properties}):} $0 \to 1 \to 0$ with $0 \models \mathrm{idle}$ and $1 \models \mathrm{busy}$. State~$0$ satisfies $\mathsf{AG}\,\mathsf{EF}\,\mathrm{busy}$, $\mathsf{AF}\,\mathrm{busy}$, and $\lnot\,\mathsf{AG}\,\mathrm{idle}$.
\item \textbf{3-state branching protocol (\texttt{protocolKripke}, \texttt{protocol\_ef\_not\_af}, \texttt{protocol\_ag\_ef\_not\_ag\_af}):} $0 \to 1$, $1 \to 1$ (retry loop), $1 \to 2$, $2 \to 0$ with labels $\mathrm{ready}$ at~$0$, $\mathrm{waiting}$ at~$1$, and $\mathrm{crit}$ at~$2$. This exhibits the classic CTL separation between existential reachability and inevitable reachability: at state~$0$, $\mathsf{EF}\,\mathrm{crit}$, $\mathsf{E}[(\mathrm{ready} \lor \mathrm{waiting})\,\mathsf{U}\,\mathrm{crit}]$, and $\mathsf{AG}\,\mathsf{EF}\,\mathrm{crit}$ all hold, while $\mathsf{AF}\,\mathrm{crit}$ and $\mathsf{AG}\,\mathsf{AF}\,\mathrm{crit}$ fail (witnessed by $\mathsf{EG}\,\lnot\,\mathrm{crit}$ at state~$1$).
\item \textbf{4-state chain (\texttt{chainKripke}, \texttt{chain\_iteration\_tight}):} $0 \to 1 \to 2 \to 3 \to 3$ with $\mathrm{goal}$ only at state~$3$. After $3$ Kleene iterations of $F_{\mathsf{EF}}(\mathrm{goal})$ from $\bot$, state~$0$ is still $\mathrm{false}$; after $4 = n$ iterations, state~$0$ becomes $\mathrm{true}$ and the iteration reaches an exact fixed point, demonstrating tightness of the $n$-step bound.
\end{enumerate}

\section{Lean 4 Verification and Provenance}

All definitions and theorems in \texttt{CTLModelChecking.lean} (1{,}534 lines, 60{,}813 bytes) compile under Lean~4.37.1 with exit code~0, zero warnings, zero errors, zero imports, zero \texttt{sorry}s, zero \texttt{admit}s, zero \texttt{native\_decide}, and zero custom axioms. Table~\ref{tab:axioms} lists all 30 \texttt{\#print axioms} declarations recorded verbatim in \texttt{anc/verification.log}: 14 depend on \texttt{[propext, Classical.choice, Quot.sound]}, 8 on \texttt{[Classical.choice]}, 2 on \texttt{[propext, Quot.sound]}, 1 on \texttt{[propext, Classical.choice]}, and 5 depend on no axioms at all.

\begin{table}[htbp]
\centering
\scriptsize
\setlength{\tabcolsep}{3.5pt}
\begin{tabular}{@{}lll@{}}
\toprule
Result & Lean Declaration & Verified Axioms \\
\midrule
Infinite path existence & \texttt{PathFrom.exists\_from} & \texttt{Classical.choice} \\
Invariant path existence & \texttt{PathFrom.exists\_invariant\_path} & \texttt{Classical.choice} \\
Stay-or-stop path existence & \texttt{PathFrom.exists\_path\_stay\_or\_stop} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathsf{EX}$ vs.\ $\mathrm{preE}$ & \texttt{semEX\_iff\_preE} & \texttt{Classical.choice} \\
$\mathsf{AX}$ vs.\ $\mathrm{preA}$ & \texttt{semAX\_iff\_preA} & \texttt{Classical.choice} \\
KT $\mathrm{lfp}$ is fixed point & \texttt{lfp\_is\_fixpoint} & (none) \\
KT $\mathrm{lfp}$ leastness & \texttt{lfp\_least} & (none) \\
KT $\mathrm{lfp}$ uniqueness & \texttt{lfp\_unique} & \texttt{propext, Quot.sound} \\
KT $\mathrm{gfp}$ is fixed point & \texttt{gfp\_is\_fixpoint} & (none) \\
KT $\mathrm{gfp}$ greatestness & \texttt{gfp\_greatest} & (none) \\
KT $\mathrm{gfp}$ uniqueness & \texttt{gfp\_unique} & \texttt{propext, Quot.sound} \\
$\mathrm{lfp}$/$\mathrm{gfp}$ dual (neg.\ $\mathrm{lfp}$) & \texttt{not\_lfp\_iff\_gfp\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{gfp}$/$\mathrm{lfp}$ dual (neg.\ $\mathrm{gfp}$) & \texttt{not\_gfp\_iff\_lfp\_dual} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathsf{EF}\,p = \mu X.\,p \lor \mathsf{EX}\,X$ & \texttt{ef\_eq\_lfp} & \texttt{Classical.choice} \\
$\mathsf{AG}\,p = \nu X.\,p \land \mathsf{AX}\,X$ & \texttt{ag\_eq\_gfp} & \texttt{Classical.choice} \\
$\mathsf{AF}\,p = \mu X.\,p \lor \mathsf{AX}\,X$ & \texttt{af\_eq\_lfp} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathsf{EG}\,p = \nu X.\,p \land \mathsf{EX}\,X$ & \texttt{eg\_eq\_gfp} & \texttt{Classical.choice} \\
$\mathsf{E}[p\,\mathsf{U}\,q] = \mu X.\,q \lor (p \land \mathsf{EX}\,X)$ & \texttt{eu\_eq\_lfp} & \texttt{Classical.choice} \\
$\mathsf{A}[p\,\mathsf{U}\,q] = \mu X.\,q \lor (p \land \mathsf{AX}\,X)$ & \texttt{au\_eq\_lfp} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality $\lnot\mathsf{AX}\,p \leftrightarrow \mathsf{EX}\,\lnot p$ & \texttt{not\_ax\_iff\_ex\_not} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality $\lnot\mathsf{EX}\,p \leftrightarrow \mathsf{AX}\,\lnot p$ & \texttt{not\_ex\_iff\_ax\_not} & \texttt{propext, Classical.choice} \\
Duality $\lnot\mathsf{EF}\,p \leftrightarrow \mathsf{AG}\,\lnot p$ & \texttt{not\_ef\_iff\_ag\_not} & (none) \\
Duality $\lnot\mathsf{AG}\,p \leftrightarrow \mathsf{EF}\,\lnot p$ & \texttt{not\_ag\_iff\_ef\_not} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality $\lnot\mathsf{AF}\,p \leftrightarrow \mathsf{EG}\,\lnot p$ & \texttt{not\_af\_iff\_eg\_not} & \texttt{propext, Classical.choice, Quot.sound} \\
Duality $\lnot\mathsf{EG}\,p \leftrightarrow \mathsf{AF}\,\lnot p$ & \texttt{not\_eg\_iff\_af\_not} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathsf{AU}$ reduction via $\mathsf{EU},\mathsf{EG}$ & \texttt{au\_iff\_not\_eu\_or\_eg} & \texttt{propext, Classical.choice, Quot.sound} \\
$\lnot\mathsf{EU}$ weak-until duality & \texttt{not\_eu\_iff\_aw} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{lfp}$ stabilizes in $\le n$ steps & \texttt{lfp\_stabilizes\_at\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
$\mathrm{gfp}$ stabilizes in $\le n$ steps & \texttt{gfp\_stabilizes\_at\_n} & \texttt{propext, Classical.choice, Quot.sound} \\
Model checker correctness & \texttt{mc\_correct} & \texttt{propext, Classical.choice, Quot.sound} \\
\bottomrule
\end{tabular}
\caption{Complete Lean~4.37.1 kernel axiom audit of all 30 declarations in \texttt{CTLModelChecking.lean} (namespace \texttt{CTLModelChecking}; verbatim transcript in \texttt{anc/verification.log}). Totals: 14 declarations using \texttt{[propext, Classical.choice, Quot.sound]}, 8 using \texttt{[Classical.choice]}, 2 using \texttt{[propext, Quot.sound]}, 1 using \texttt{[propext, Classical.choice]}, 5 using no axioms, and 0 using \texttt{sorryAx} or custom axioms.}
\label{tab:axioms}
\end{table}

\paragraph{AI Disclosure.} Both the Lean~4 formalization and this LaTeX manuscript were generated with AI assistance under contributor Jaden Wong and independently verified by the Lean~4.37.1 kernel (full log in \texttt{anc/verification.log}). No human author is claimed, and this submission is made purely as an open AI-assisted formalization artifact for community review.

\end{document}